\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,margin=1.08in,headheight=14pt,headsep=17pt]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,booktabs}
\definecolor{ink}{HTML}{113858}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Covering fixed-length chains in the Boolean lattice at the balanced bound},
  pdfauthor={Nicholas Beauchamp}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\numberwithin{equation}{section}
\newcommand{\lean}[1]{{\small\ttfamily\color{ink}\detokenize{#1}}}
\newcommand{\repo}{https://github.com/OneMoreCupOfCoffee/boolean-chain-covers}
\newcommand{\src}[2]{\href{\repo/blob/v1/#1}{\lean{#2}}}
\allowdisplaybreaks[1]
\title{\vspace{-2em}\color{ink}\bfseries Covering fixed-length chains in the Boolean lattice\\at the balanced bound}
\author{\href{https://orcid.org/0009-0003-4940-3863}{Nicholas Beauchamp}}
\date{\small Preprint v1\quad\textbullet\quad 18 December 2026}
\begin{document}
\maketitle
\begin{abstract}
A permutation of $[n]$ covers a chain of subsets if each set is an
initial segment of that permutation. Let $N(n,r)$ be the minimum
number of permutations needed to cover every strict $r$-term chain.
For any prescribed sequence of sizes, a permutation covers just one
such chain. Write $M(n,r)$ for the largest number of chains with
the same sequence of sizes. We prove that $N(n,r)/M(n,r)\to1$ for
each fixed $r\ge2$ as $n\to\infty$, answering Question~4.1 of Nagy
and Patkós. Our direct Boolean proof groups chains into products
of pieces of symmetric chains. Within each class of products we
construct a random family that fits one permutation. For fixed
auxiliary parameters its size stays bounded as $n$ grows, and the
conditional probability of including one product given another tends
uniformly to zero. This permits rounding a weighted cover with vanishing
relative loss. We bound the cost of exceptional chains separately.
The limit is formalized in Lean~4.

\end{abstract}

\section{The covering problem}\label{sec:intro}

Consider the ordering $4,1,6,2,3,5$ of $[6]$. Cutting it after the
second and fourth positions gives
$\{1,4\}\subsetneq\{1,2,4,6\}$. Move the first cut one position
to the left and the same ordering gives
$\{4\}\subsetneq\{1,2,4,6\}$. At positions two and four, however,
this ordering can give only the first pair. There are
$\binom64\binom42=90$ pairs with those two sizes. Covering them
requires at least 90 orderings.

How many extra orderings do we need to cover pairs of every size?
We show that the extra cost, relative to the largest of these counting
bounds, tends to zero as $n$ grows. The same conclusion holds for
any fixed number of cuts.

Let $[n]=\{1,\ldots,n\}$ and $1\le r\le n+1$.
An \emph{$r$-flag} is a sequence
$A_1\subsetneq\cdots\subsetneq A_r$ of subsets of $[n]$.
A chain is any collection of subsets totally ordered by inclusion.
It covers the flag when it contains all $r$ members. Following
Nagy and Patkós~\cite[Definition 1.1]{np}, write $N(n,r)$ for the least number of
chains that suffice to cover every such flag. We allow $A_1=\varnothing$
and $A_r=[n]$. Each covering chain extends to a maximal one by ordering
its successive differences, including the two end differences.
We may therefore count permutations. Different flags can use different
permutations. All the sets in one flag must be prefixes of the same
permutation, where we regard a prefix as a set.

Write $q=r+1$. A flag of profile $a=(a_0,\ldots,a_r)$ has successive
difference sizes
\[
 |A_1|,\ |A_2\setminus A_1|,\ldots, |A_r\setminus A_{r-1}|,\ n-|A_r|.
\]
The \emph{layer} of flags with this profile contains $\binom{n}{a_0,\ldots,a_r}$ flags. Every
permutation meets that layer once, so
\begin{equation}\label{eq:lower}
 N(n,r)\ge M(n,r):=
 \max_{\substack{a_i\ge0,\ \sum_i a_i=n\\a_i>0\ (1\le i<r)}}
 \frac{n!}{\prod_{i=0}^r a_i!}.
\end{equation}
Put one unit in each interior part and the remaining $n-r+1$
units in the first part. This gives a feasible profile even at
$n=r-1$, where it is unique. In that case $M(n,n+1)=n!$.
All $n!$ permutations together cover every flag, so
$N(n,n+1)=n!$ as well.

When two parts differ by at least two, moving a unit from the larger
part $i$ to the smaller part $j$ multiplies the coefficient by
$a_i/(a_j+1)>1$.
For $n\ge q$, a balanced profile is admissible. Thus $M=M(n,r)$
is also the maximum over all profiles allowing empty differences.
Writing $n=qm+e$, $0\le e<q$, gives
$M=n!/((m!)^{q-e}((m+1)!)^e)$.

\begin{theorem}\label{thm:main}
For each fixed integer $r\ge2$,
\[
             \lim_{n\to\infty} \frac{N(n,r)}{M(n,r)}=1.
\]
\end{theorem}

In the opening example, 90 orderings do suffice. Nagy and
Patkós~\cite[Section 2.6]{np} report $N(6,2)=M(6,2)=90$, but also
$N(5,2)=31$ and $M(5,2)=30$. Exact equality can therefore fail.
We give no rate of convergence.

\subsection{Where the difficulty lies}

For $r=1$ a symmetric chain decomposition gives the exact
middle-layer bound~\cite{btk}. For fixed $r\ge2$, Nagy and
Patkós~\cite[Theorem 1.4]{np} obtained the upper factor
$(r/2+o(1))\log n$ over~\eqref{eq:lower}. Their Question~4.1 asks for
the factor $1+o(1)$. Theorem~\ref{thm:main} gives this factor. Together with the
classical case, it proves their Conjecture~1.3. We leave aside the
regime where $r$ is close to $n$.

The fractional problem already has value $M$. Indeed, distribute
total weight $M$ uniformly over all permutations. A flag in a layer
of size $L$ receives weight $M/L\ge1$. Conversely, sum the covering
constraints over a largest layer. Each chain meets at most one flag
in the layer, so the total weight is at least $M$. In the covering
hypergraph, a permutation is incident with $\binom{n+1}{r}$ flags.
The size of a covering set therefore grows with $n$. The general rounding
bound of Lovász~\cite{lovasz} allows a logarithmic loss here. A theorem of Kahn, in the form recorded by Kahn and
Kayll~\cite[Theorem 1.2]{kk}, gives near-optimal rounding at bounded
edge size and small pair weights. Applying it here requires changing
what counts as a vertex and arranging which vertices can be selected
together.

Our vertices will be products of chain pieces, each of which may
already contain many flags. With $K$ fixed, a random edge will contain
at most $K^r$ vertices even as $n$ grows. One permutation must witness
the entire edge. Each vertex needs enough weight. In addition, given
that a vertex is selected, the conditional probability of selecting
any specified second vertex must tend uniformly to zero. To obtain enough weight at a vertex, we count the ways to reach
it by reversing changes in a word. To control pairs we reserve
marked sites. A transition between two prescribed vertices requires
a particular marked site to be among a few chosen from a large set.

\paragraph{Relation to the companion paper.}
The classification in~\cite{graded} includes Theorem~\ref{thm:main}
as the case of the two-element chain $0<1$. Indeed, identify a binary
vector with its set of ones. The interval condition there is satisfied
by sending one unit of flow from $1$ to $0$ and using zero flow on
singleton intervals. The two papers thus give the same Boolean
conclusion. Both use products of chain pieces, a count of earlier
configurations and rounding. The proof here uses
symmetric chains in Boolean cubes. When several cuts select the
same group of sites, we synchronize their bands and count their
contribution directly. The accompanying formal proof states the limit
in terms of chains of subsets and multinomial coefficients.

\subsection{Words, parameters and proof plan}

Encode a flag by a word $x\in\{0,\ldots,r\}^n$ in which the sites carrying
letter $i$ are in difference $i$. Its cut at $j$ is
$\{u:x_u<j\}$ and its rank is $R_j(x)=|\{u:x_u<j\}|$, $1\le j\le r$.
Sorting the sites by letter gives a witnessing permutation.
Our cut $j$ is cut $j-1$ in the zero-based formalization.

We work with all words, so consecutive cuts may agree.
This leaves the covering requirement unchanged for $r\le n+1$.
Indeed, delete repeated sets from the cuts and extend the remaining
chain to a maximal one. It has $n+1$ members, so we can add enough
of them to obtain a strict $r$-flag containing every original cut.
Any ordering covering that flag realizes the word. Conversely every
strict flag gives a word by the encoding above. This argument works
for each family of permutations separately. Beyond the stated range
the empty family covers all strict flags vacuously but covers no word.

Fix $\gamma>0$ and put $\delta=\min(\gamma/10,1/4)$. We seek at most
$(1+\gamma)M$ permutations. The choice of parameters is
\[
 (r,\delta)\quad\longrightarrow\quad T\quad\longrightarrow\quad K
            \quad\longrightarrow\quad n .
\]
First choose $T$ so that ranks outside a central region can be covered
for $\delta M$. The argument in Section~\ref{sec:outer} uses an auxiliary
layout fixed before this choice. Subdivide the central region into
$K$ bands per coordinate. Choose $K$ sufficiently large for the bounds that improve with $K$.
With $K$ now fixed, take $n$ sufficiently large for the remaining
estimates.

\begin{center}
\small
\begin{tabular}{@{}p{.27\linewidth}p{.65\linewidth}@{}}
\toprule
Section & Contribution to the proof\\
\midrule
\ref{sec:central}. Local counts & At most $\delta M$ permutations for exceptions and a lower bound on the probability of selecting each remaining tile.\\[3pt]
\ref{sec:joint}. Joint experiment & One law per partition with a common permutation, equal marginals and small pair probabilities.\\[3pt]
\ref{sec:rounding}. Rounding & Permutations covering the retained tiles at a cost close to that of the weighted cover.\\[3pt]
\ref{sec:outer}. Exterior & A budget $\delta M$ outside the grid, uniform for all sufficiently large $K$.\\
\bottomrule
\end{tabular}
\end{center}

\noindent
The construction assigns each cut to one of $B=\lceil K^{5/4}\rceil$
groups of sites. Cuts assigned to the same group form a class.
For a partition $c$ of the $r$ cuts into $d$ classes put
\[
 p_c=\frac{(B)_d K^{r-d}}{B^r},
 \qquad (B)_d=B(B-1)\cdots(B-d+1).
\]
There are $(B)_d$ assignments of distinct labels to the classes.
For $d=r$ we have $p_c\le1$. Otherwise $p_c\le (K/B)^{r-d}
\le K^{-1/4}$. With only finitely many partitions,
$\sum_c p_c\le1+\delta$ for all sufficiently large $K$. For instance
when $r=2$ the sum is $(1-1/B)+K/B$. The two terms have a simple interpretation. When the two cuts
use different groups of sites, they can visit $K^2$ pairs of bands.
When they share a group they visit only $K$ pairs, so the cost per
assignment grows by a factor of $K$. The weight $1/B$ of shared
assignments is small enough to absorb this loss.

Theorem names in typewriter font link to the corresponding Lean
declarations. We usually omit the common namespace \lean{Dasef}.
These links locate the quantified bounds behind the asymptotic
estimates.

Section~\ref{sec:formal} describes the scope of verification and
the substantial role of AI in developing the proof and manuscript.

\section{The central cells and the cost of a tile}\label{sec:central}

For a single cut, a symmetric chain decomposition turns many adjacent ranks
into a covering problem on just one rank. To extend this idea to several
cuts, we vary the cuts on disjoint sets of
sites. A product of chain pieces, called a \emph{tile}, then fits on one
permutation. The harder step is to use that permutation again in other
cells. For this we need the motion of each cut to reveal which sites it
is using. A small set of marked sites records this information in the word
itself.

\subsection{Cells, blocks and markers}

Write the letters as \(0,\ldots,r\), so cut \(j=1,\ldots,r\) has rank
\(R_j(x)=|\{i:x_i<j\}|\). Changing \(j\) to \(j-1\) increases just
\(R_j\) by one. Fix \(T>0\) and \(0<\delta<1\). All assertions below
about sufficiently large parameters mean first all sufficiently large
\(K\), then all sufficiently large \(n\) for each such \(K\). Put
\[
 \ell_j=\left\lfloor jn/q-T\sqrt n\right\rfloor,\quad
 h=\left\lfloor 2T\sqrt n/K\right\rfloor,\quad w=h-1.
\]
In cell \(t\in\{0,\ldots,K-1\}^r\) the ranks are
\(R_j=\ell_j+t_jh+u_j\), \(0\le u_j\le w\). These cells partition the
central box. Let \(L_t\) be the size of the layer \(u=0\), so \(L_0\)
refers to the lower corner of the whole box. To pass through one band
and on to the next, the cut makes \(w\) ordinary moves and one marker
move. Keeping the distinction between \(w\) and \(h\) will matter when
we undo the ordinary moves.

For the layout put
\[
\begin{aligned}
 B&=\lceil K^{5/4}\rceil,& S&=\lceil n^{3/5}\rceil,& m&=B\,r!\,S,\\
 s&=\lfloor n^{9/10}\rfloor,&
 b&=\left\lfloor\frac{n-rs}{rB}\right\rfloor .
\end{aligned}
\]
Two scale choices explain the construction. Since \(B/K\to\infty\),
each \(p_c\) for \(d<r\) tends to zero. At the same time
\(w/\sqrt b=O_{r,T}(K^{-3/8})\) for large \(n\).
Also \(S\) grows faster than the width, allowing many orientations
to be tested, while \(s/m\) grows at fixed \(K\), leaving many sites
with any required residue.

Reserve disjoint marker regions \(U_j\) of \(s\) sites each. Make \(B\)
groups of \(r\) ordinary blocks of \(b\) sites each. The remaining sites
stay fixed. Within each \(U_j\), assign residues \(z_i\) modulo \(m\)
with multiplicities differing by at most one. Write \(U_{j,z}\) for the
sites of residue \(z\) there. Define
\[
 H_j(x)=\sum_{\substack{i\in U_j\\ x_i<j}}z_i\pmod m .
\]
Fix a bijection from the residues to triples consisting of a group, a
permutation of its \(r\) blocks and a seed in \(\{1,\ldots,S\}\).
Decode \(H_j(x)\) as \((g_j,\pi_j,e_j)\).

Equality of the \(g_j\) partitions the cuts into classes. In each class,
the least cut is the leader. If the class in increasing order is
\(j_1,\ldots,j_a\), give \(j_i\) block \(\pi_{j_1}(i)\) in their common
group. Each cut keeps its own seed. Thus the \(r\) selected blocks are
distinct, even when groups coincide. Editing ordinary blocks cannot
change this assignment.

\subsection{How a cell is tiled}

In the block selected for cut \(j\), only the sites carrying \(j-1\)
or \(j\) are free. Their number is \(f_j\). A subset of these sites
specifies where to put \(j-1\), with \(j\) on the others. Reset every free
site to \(j\). Call the resulting word, together with its cell, a
\emph{skeleton}. It determines the selected blocks and the free sites.
If the observed number of smaller letters in the block was \(a_j\),
the allowable subset sizes are
\[
 [k_j,k_j+w],\qquad k_j=a_j-u_j.
\]
Indeed \(k_j\) is the difference between \(\ell_j+t_jh\) and the rank
of the reset word at cut \(j\). This shows why two observations giving
the same skeleton give the same bands. We use only skeletons arising
from regular words, defined below. Their bands are feasible. All fills
within those bands are included, even when the fill itself is irregular.

Recall the elementary symmetric chain construction on \(f\) sites.
Begin with the chain consisting of the empty set on zero sites.
When adjoining a site \(v\) to \(f\) sites, extend each chain
\(A_i,\ldots,A_{f-i}\) by \(A_{f-i}\cup\{v\}\). Make a second chain
from \(A_i\cup\{v\},\ldots,A_{f-i-1}\cup\{v\}\) when nonempty.
These chains partition the enlarged cube and again have endpoint ranks
summing to its dimension. In the band \([k,k+w]\) every nonempty
intersection with a chain passes through the rank
\[
 p=\max\{k,\min\{k+w,\lfloor f/2\rfloor\}\}.
\]
Consequently the number of pieces equals
\(C(f,k)=\binom fp=\max_{k\le i\le k+w}\binom fi\).
A piece need not reach either end of the band. For instance, the band
\(1,2,3\) in the four-cube has six pieces, two of which consist of a
single set of size two.

A fixed table gives an ordering of the sites for every block, cut and
seed. We call the chosen ordering an \emph{orientation}. Restrict the ordering to the free sites and use it to transport
the symmetric decomposition. One piece for each cut gives a tile.
For a skeleton write
\[
 P_*=\prod_j C(f_j,k_j),\qquad L_*=\prod_j\binom{f_j}{k_j}.
\]
These count its tiles and its words at the low corner respectively.
From any member one recovers the skeleton and the piece in every
coordinate. Thus distinct tiles are disjoint. Within a tile, the prefix
sets at a given cut form a chain, and every set at a smaller cut is
contained in every set at a larger one. The latter follows since a free
site varies between consecutive letters at just one cut. Ordering the
successive differences of this nested family realizes the whole tile
on one permutation. The formal ingredients are
\src{proof/ChainBand.lean\#L231}{Chains.Band.meeting_count}, \src{proof/CentralCell.lean\#L38}{Central.make} and
\src{proof/CentralTiles.lean\#L73}{Central.covers}.

\subsection{Schedules that can revisit the grid}

Fix a partition \(c\) of the cuts into \(d\) classes. Draw a schedule
\(\sigma\) as follows. In each class the leader keeps the band labels
\(0,\ldots,K-1\). Each other cut \(j\) independently permutes these
labels uniformly, with \(s_j(a)\) the new label of local band \(a\).
Take \(s_j\) to be the identity for leaders. A \emph{slot} is a class
and a new label. Assign the \(dK\) slots to groups by one uniform
injection, possible since \(B\ge rK\) eventually. Draw a uniform block
permutation and a uniform seed independently at every cut and local
band, independently also of the preceding choices.

At band \(a\) of cut \(j\) let \(h_j(a)\) encode the group of its slot,
its own permutation there and its own seed. At a common slot, the
leader's permutation assigns distinct blocks as above. In particular
all \(rK\) assigned blocks are distinct. If one slot is specified in
each class, the \(r\) simultaneous residues decode exactly the intended
blocks and seeds. For example, two cuts sharing a group can visit only
\(K\) synchronized pairs of bands in this schedule. Two cuts in different
classes can visit all \(K^2\) pairs. The cost of sharing a group enters
through the following probability.

For a word \(x\) in cell \(t\) whose group tuple has partition \(c\),
agreement requires the labels \(s_j(t_j)\) to coincide within classes
and \(h_j(t_j)=H_j(x)\) for all \(j\). Its probability is
\begin{equation}\label{eq:central-agree}
 W_c=K^{d-r}\frac{1}{(B)_d}\left(\frac Bm\right)^r .
\end{equation}
Each follower contributes \(1/K\), the prescribed groups on the \(d\)
current slots cost \(1/(B)_d\), and the prescribed permutation and seed
at each cut cost \(1/(r!S)\). Given agreement, the remaining slots
are uniformly injected into the \(B-d\) remaining groups, by counting
completions. The unused permutation and seed entries retain their
product law. See \src{proof/MixSchedule.lean\#L48}{Mix.agreement} for the probability,
\src{proof/MixMasked.lean\#L67}{Mix.full_average} for conditioning and \src{proof/MixSchedule.lean\#L59}{Mix.marker_price}
for the resulting constant.
The unconditioned schedule law is common to all tiles in the partition. A disagreement
contributes zero.

\begin{proposition}[Central estimate]\label{prop:central}
For the parameters above, one can fix a single orientation table and
cover the central box by at most \(\delta M\) exceptional permutations
together with disjoint retained tiles. Each retained tile contains a
regular word. For each such word \(x\), let \(c\) be the equality
partition of its group tuple, with \(d\) classes. Under the
unconditioned schedule law for this \(c\), the local designation
probability defined below satisfies
\[
 \mathbb E_\sigma P(x\mid\sigma)\ \ge\
 \frac{(1-\delta) B^r}{M K^{r-d}(B)_d}=\frac1{D_c},
 \qquad D_c=\frac{M p_c}{1-\delta},\qquad
 p_c=\frac{(B)_d K^{r-d}}{B^r}.
\]
\end{proposition}

This is a marginal estimate. The next section realizes these estimates
on common paths. The proof here has three parts. We first count ways
to reach a fixed tile, then show that earlier bands usually admit enough
reverse moves, and finally bound the number of tiles lost at the current
bands.

\subsection{Counting a completed designation}

Suppose \(\sigma\) agrees with the target \(x\). Start uniformly among
the \(I_\sigma\) words at ranks \(\ell_j\) having
\(H_j=h_j(0)\) for all \(j\). In the transition from band \(a\) to
\(a+1\) of cut \(j\), change one uniformly chosen site bearing \(j\)
to \(j-1\) in row \(U_{j,h_j(a+1)-h_j(a)}\). This advances the marker to
its required value. In every ordinary block of the schedule, use the
free sites and smaller-letter count \(k\) of the start to form the
band \([k,k+w]\). Resample the smaller-letter sets as follows.
\begin{enumerate}
 \item Choose a piece uniformly among the \(C(f,k)\) pieces in the
 band, oriented by the specified seed.
 \item Choose a uniform \(k\)-subset of its first set and a uniform
 \((k+w)\)-superset of its last set, independently given the piece.
\end{enumerate}
This replaces the initial subset by the lower endpoint while preserving its size. All block
draws are independent given the start. An impossible move anywhere,
including after the target, gives no designation. Its probability
remains in the experiment.

Compare each local band \(a\) with \(t_j\) at its own cut. For \(a<t_j\)
we require the upper endpoint seen in \(x\), for \(a>t_j\) its lower
endpoint, and for \(a=t_j\) the piece containing its subset. Require
also that the start and target have identical active sites (those
bearing the two movable letters) in every scheduled block and marker
row, that their frozen letters agree and that the target marker sets
are reached. In the current block with initial count \(k\), the target
must have \(k+u_j\) smaller letters. It prescribes the piece but
neither endpoint, allowing pieces that miss the low rank.
Let \(P(x\mid\sigma)\) be the probability of these requests and
completion, set to zero on disagreement.

Index the scheduled blocks by \(i=(j,a)\). From \(x\) one reads
\(f_i\) and recovers \(k_i\) by subtracting \(w,u_j,0\), respectively,
from the observed smaller-letter count in earlier, current and later
blocks. Let \(p_i\) be the probability of the block request above.
At marker row \(\nu=(j,z)\), write \(A_\nu,B_\nu\) for the observed
counts of \(j-1,j\), and \(v_\nu\) for the number of preceding moves
there. For feasible bands and sufficient marker counts in both
directions we obtain
\begin{equation}\label{eq:central-exact}
 P(x\mid\sigma)=
 \frac1{I_\sigma}
 \prod_\nu\frac{\binom{A_\nu}{v_\nu}}{\binom{B_\nu+v_\nu}{v_\nu}}
 \prod_i\left[\binom{f_i}{k_i}p_i\right].
\end{equation}
Indeed there are \(\binom{A_\nu}{v_\nu}\) choices of which observed
smaller letters were changed. In the resulting start the prescribed
set must be chosen from \(B_\nu+v_\nu\) sites without replacement.
Future choices integrate to one when feasible. Each ordinary block
admits all \(\binom{f_i}{k_i}\) starting subsets, since it is redrawn.
Each combination restores the initial ranks because the reduction at
cut \(j\) is \(t_jw+u_j+t_j=t_jh+u_j\). The marker increments telescope
to \(h_j(t_j)-h_j(0)\). Thus there is no further compatibility factor.
The denominator counts the whole initial fibre, including incompatible
starts. See \src{proof/WordExperiment.lean\#L89}{Realization.designation}.

\subsection{Uniform estimates before fixing a target}

Put \(y=n^{1/20}\), \(\beta=y^{-1/2}\), \(\rho=1-4q/y\) and
\(\eta=\delta/3\). We record three estimates that allow the seed
averages in \eqref{eq:central-exact} to be taken separately.

\paragraph{Initial fibres.}
Uniformly in the prescribed residues, at fixed \(K\),
\begin{equation}\label{eq:central-fibre}
 I_\sigma=(1+o_n(1))L_0/m^r.
\end{equation}
To see this, partition the sites into the marker regions and a single
remaining row. Condition on the counts of all letters in each row. Arrangements
within the rows are then independent. At cut \(j\) the marked subset
\(\{i\in U_j:x_i<j\}\) is uniform given its size \(k+1\).
Except with probability
\(O(e^{-c_0s})\), these sizes are bounded away from both \(0\) and \(s\)
as fractions of \(s\), by the hypergeometric tail bound and the initial
ranks. Here and below positive constants in decay estimates may depend
on \(r,T\).

Expose the marked sites in uniformly random order. The first \(k\)
form a uniform \(k\)-subset of \(U_j\). Given this subset, the last
site is uniform on its complement (\src{proof/MarkerHash.lean\#L47}{MarkerHash.last_site}).
The first \(k\) sites determine the residue needed from the last one.
For each residue the number still
available has mean \(D+O(1)\), where \(D=(s-k)/m\). With
\(\alpha=1/y\), the probability that \emph{any} count lies outside
\([(1-\alpha)D,(1+\alpha)D]\) is at most
\(2m\exp(-c_1\alpha^2D)\) eventually. For completeness, for a uniform
\(l\)-subset of \(s\) sites and a fixed subset of size \(a\), its
intersection size \(X\) satisfies
\[
 \Pr(X\ge H)\le
 \frac{\binom at\binom{s-t}{l-t}}{\binom Ht\binom sl}
 \le\left(\frac{al}{(H+1-t)(s+1-t)}\right)^t
\]
by counting \(t\)-subsets in the intersection. Here \(1\le t\le\min\{l,a,H\}\). Use this on the unused
and exposed parts of each residue class, with \(t=\lfloor\alpha D/4\rfloor\).
The first bad integer threshold exceeds the corresponding mean by
at least \(\alpha D-1\). The denominator factor \(H+1-t\) therefore
exceeds the mean by at least \(3\alpha D/4\), while \(al/(s+1-t)\)
exceeds it by at most \(2t\). Both means are \(O(D)\).
This proves the asserted exponential bound. Since
\(D=\Theta_K(n^{3/10})\), the error is \(o(1/m)\). Even if the required residue depends on the exposed sites, its
conditional probability on the good event lies between
\((1-\alpha)/m\) and \((1+\alpha)/m\). The last-site
probability is consequently \((1+o_n(1))/m\), uniformly. Multiplying
conditionally and using \(m^r e^{-c_0s}=o(1)\) proves
\eqref{eq:central-fibre}. We write \(\kappa_n L_0/m^r\) for a uniform
upper bound, \(\kappa_n\to1\). See \src{proof/MarkerRate.lean\#L197}{MarkerRate.hash_central}
and \src{proof/Stamp.lean\#L46}{Stamp.normalize}.

\paragraph{Regular counts.}
On each ordinary block and each \(U_{j,z}\), require every letter
count in a row of size \(l\) to be at least \((1-1/y)l/q\).
Each row has at least \(y^3\) sites eventually. For the uniform law on
all \(q^n\) words the binomial lower tail bounds the failure probability
per test by \(\exp(-l/(4qy^2))\). Since the rows are disjoint and
\(q^n\le(n+1)^q M\), the number of failing words is at most
\(nq(n+1)^q e^{-y/(4q)}M\le\eta M\).

On a passing word each count differs from \(l/q\) by at most \(l/y\),
by summing the other lower bounds. On ordinary blocks, eventually
\(w\le b/(4q)\) and all counts lie within a tenth of \(b/q\).
Hence every reconstructed band satisfies
\[
 b\le 4qf,\qquad f\le4k,\qquad 4(k+w)\le3f .
\]
For example \(k\) and \(f-k-w\) are both at least \(0.65b/q\),
while \(f/4\le0.55b/q\). On marker rows, \(K\le l/y\) eventually.
Both letters can supply all requests, even if a residue repeats.
In each falling factorial ratio in \eqref{eq:central-exact} the
individual factors are at least
\((1-2q/y)/(1+2q/y)\ge\rho\).
This gives the lower bound \(\rho^{rK}\) for the marker product
(\src{proof/Gross.lean\#L27}{Gross.count}, \src{proof/StockStamp.lean\#L59}{Stock.actual}).

\paragraph{One orientation table.}
For a specified upper or lower endpoint, multiply its probability by
the size of its rank. Under a uniform ordering of the free sites the
mean of this normalized probability is one, by symmetry. For every
ordering it is at most \(w+1\). Indeed, fixing the last occupied rank
\(a\) of a piece, a specified upper set of size \(u=k+w\) contains at
most \(\binom ua\) candidate last sets, each belonging to one piece.
Their normalized contribution is bounded by
\[
 \frac{\binom fu\binom ua}{C(f,k)\binom{f-a}{u-a}}
 =\frac{\binom fa}{C(f,k)}\le1 .
\]
Sum over \(a\). Complementation gives the lower version.

Draw all entries of the orientation table independently and uniformly.
For a fixed test the \(S\) normalized values are independent. Each
ordering restricts uniformly to the free sites. The probability of a sample
mean below \(1-\beta\) is at most
\(\exp(-S\beta^2/(4h))\) by the multiplicative lower tail bound after
division by \(h=w+1\). List for each word every possible assignment
of blocks, cuts, bands and offsets giving feasible requests. There
are at most \(C_{r,K}h^r\) endpoint tests per word, with all assignments
listed before drawing the table. The expected number of failing words
is at most
\[
 (n+1)^q M C_{r,K}h^r \exp(-S\beta^2/(4h))\le\eta M,
\]
since \(S\beta^2/h\) grows at least as a positive multiple of
\(n^{1/20}\) at fixed \(K\). Fix a table attaining this bound.
Tests on different words may be dependent. Call a word \emph{regular}
if it passes both this test family and the count tests. At most
\(2\eta M\) words have been set aside. See \src{proof/OrientSelection.lean\#L47}{Orient.simultaneous}
and \src{proof/RosterApply.lean\#L20}{Roster.select}.

\subsection{The likelihood of reversing earlier moves}

Fix \(t\) and a tuple \(g\) of groups, allowing repetitions. Let
\(c=\ker g\) be the partition by equality of the \(g_j\).
Draw the synchronization uniformly among those satisfying
\(s_j(t_j)=t_{j_*}\), where \(j_*\) is the leader of \(j\)'s class.
Assign the \(d\) current slots to their prescribed groups and inject
the remaining slots uniformly into the unused groups. In a free slot
the earlier cuts use a uniform injection into the \(r\) blocks, since
the leader's uniform permutation restricts to such an injection.
A slot can contain earlier and later cuts together, and its leader
may be among the later cuts. Include all
\(d(K-1)\) free slots in the group injection, even those without an
earlier cut. This law depends only on \(t\) and \(g\). We can therefore
test it on any word, even one whose markers decode to a different
tuple (\src{proof/MixSchedule.lean\#L33}{Mix.conditioned}, \src{proof/CensusTail.lean\#L29}{Census.raw}).

Let \(a\) denote a draw of this assignment, including the synchronization.
For each earlier block the smaller-letter count \(z\) observed in \(x\)
is the high endpoint. The number of possible initial subsets divided by
the number of possible high endpoints is
\[
 \frac{\binom f{z-w}}{\binom fz}.
\]
Take the ratio to be zero if \(z<w\). Write \(R_a^-(x)\) for the
product over earlier blocks and \(\overline R(x;g)\) for its average
over \(a\). In particular it is unchanged by editing any block of a
group in \(g\).

For a regular member \(x\) of a tile, take \(g\) to be its decoded
tuple. Condition on agreement and expose the synchronization, the
entire group injection and all block permutations, including the
placements of later cuts. The noncurrent seeds are still independent
and uniform. Their values can affect the marker histories. Therefore,
in \eqref{eq:central-exact} first replace the marker product and the
inverse fibre size by the lower bounds uniform in the seed vector.

For a noncurrent block \(i=(j,a')\), put
\(c_i=\binom{f_i}{k_i+w}\) if \(a'<t_j\), and
\(c_i=\binom{f_i}{k_i}\) if \(a'>t_j\). Write \(p_i(e)\) for its
request probability at seed \(e\). For the remaining factors the
conditional expectation over the noncurrent seeds is
\[
 \mathbb E\prod_i c_i p_i
   =\prod_i\left(\frac1S\sum_{e=1}^S c_i p_i(e)\right)
   \ge (1-\beta)^{r(K-1)},
\]
where the products run over noncurrent blocks. Each request now
depends only on its own seed and the lower bound is the orientation
test for \(x\). Restoring the factors \(\binom{f_i}{k_i}/c_i\) gives
exactly \(R_a^-(x)\). For a current block the request probability is
\(1/C(f,k)\), with orientation fixed by \(x\), so the current factors
give \(L_*/P_*\). We may now forget the unused placements and average
over \(a\). Using \eqref{eq:central-agree} and weakening the exponent
from \(r(K-1)\) to \(rK\),
\begin{equation}\label{eq:central-raw}
 \mathbb E_\sigma P(x\mid\sigma)\ \ge\
 W_c\,\frac{m^r}{\kappa_n L_0}\,
 \rho^{rK}(1-\beta)^{rK}\,
 \frac{L_*}{P_*}\,\overline R(x;g).
\end{equation}
Here the entire assignment is averaged with its original weights.
There has been no conditioning on feasibility. The estimate is
\src{proof/ActualAverage.lean\#L23}{Realization.average} with the schedule law in
\src{proof/SharedSchedule.lean\#L62}{Shared.physical_price}.

The main difficulty is the last factor. An estimate of its mean
over the layer would allow a large fraction of words to have very few
predecessors. We need a lower tail bound for the function obtained
by first averaging over assignments at each word. We apply the bound
to each fixed $g$ and take a union over $g$ before reading the markers.

\begin{lemma}[Earlier bands]\label{lem:central-tail}
Put \(\theta=K^{-1/16}\). For every fixed positive integer \(A\),
uniformly in \(t\) and in the prescribed \(g\), a uniform word \(X\)
on the \emph{whole} low layer of cell \(t\) satisfies
\[
 \Pr\!\left(\overline R(X;g)<(1-\theta)L_0/L_t\right)\le K^{-A}
\]
for large \(K\) and then large \(n\).
\end{lemma}

\begin{proof}
We give the discrete moment argument. In this proof \(K\) is fixed
while \(n\) tends to infinity. Constants surviving this limit must be
controlled as \(K\) increases.

\paragraph{Changing the layer.}
Let \(\mu\) denote the letter margin vector of the low layer, and write
\(\mathcal L(\mu)=n!/\prod_j\mu_j!\). Tabulate letters separately in
the \(rB\) ordinary blocks and in one extra row containing all remaining
sites. A table \(X\) of row sizes \(n_i\) and margins \(\mu\) has mass
\[
 \mathcal P_\mu(X)=\frac{1}{\mathcal L(\mu)}
                  \prod_i\frac{n_i!}{\prod_j X_{ij}!}.
\]
Use \(X\) also for the table of the sampled word. In an earlier block
of cut \(j\), undoing the ordinary moves adds
\(w(\mathbf e_j-\mathbf e_{j-1})\) to its row. Let \(d_a\) be the
resulting array of changes and \(v\) its column sums. In particular
\[
 v=\sum_{j=1}^r t_jw(\mathbf e_j-\mathbf e_{j-1})
\]
is independent of \(a\). Direct cancellation of factorials gives
\[
 Y_a(X):=\frac{\mathcal P_{\mu+v}(X+d_a)}{\mathcal P_\mu(X)}
        =\frac{L_t}{\mathcal L(\mu+v)}R_a^-(X).
\]
Mass at an invalid table is zero. The ranks for \(\mu+v\) are
\(\ell_j+t_j\). At most \(rK\) further unit changes take these ranks
to \(\ell_j\). Each corresponding multinomial ratio is
\(1+O_{r,T,K}(n^{-1/2})\), since the counts are \(n/q+O_{r,T,K}(\sqrt n)\).
Thus \(\mathcal L(\mu+v)/L_0\ge1-\theta/2\) eventually.

\paragraph{Products of translated masses.}
Let \(l=8A+1\) and take \(2l\) independent copies of the assignment.
For a pair \(a,a'\) put
\[
 L=\frac{n}{rBq},\qquad
 U(a,a')=\sum_{i\ {\rm ordinary}}\frac{\langle d_{a,i},d_{a',i}\rangle}L
              -\frac{\|v\|^2}{rBL}.
\]
The subtraction removes the common displacement of the margins.
For a common set \(\mathcal W\) of tables of mass \(1-o_n(1)\)
and every \(J\subseteq\{1,\ldots,2l\}\) we claim
\begin{equation}\label{eq:central-transport}
 \mathbb E_X\left[{\bf1}_{\mathcal W}\prod_{i\in J}Y_{a_i}(X)\right]
 =\exp\!\left(\sum_{\substack{i<j\\i,j\in J}}U(a_i,a_j)\right)+o_n(1).
\end{equation}
The error here may depend on \(K,l\). No assumption of unit mean
for the untruncated \(Y_a\) is needed.

Here are details of the truncation. In ordinary cells and margins use
reference counts \(L\) and \(n/q\) respectively and radius \(y^{19}\),
where \(y=n^{1/20}\). In the extra row use \((n-rBb)/q\) and radius
\(y^{14}\). A single translation changes each cell and each margin by
at most \(H=2rT\sqrt n\). Define \(\mathcal W\) by reducing each radius
by \((2l+2)H\) at the initial table. Every partial translate then lies
within the full radii, where all counts are positive for large \(n\).

Write \(D_J=\sum_{i\in J}d_{a_i}\). We need the mass of the image
of this window in each destination layer. More precisely,
\[
 1-O_{K,l}(n^{-1/5})\ \le\
 \sum_{X\in\mathcal W}\mathcal P_{\mu+|J|v}(X+D_J)\ \le\ 1 .
\]
The upper bound follows by injectivity. For the lower bound, in each
layer of margins \(\mu+i v\), \(0\le i\le2l\), the ordinary cell means
differ from \(L\) by \(O_{K,l}(n^{9/10})\) and the extra-row means
from their reference by \(O_{K,l}(n^{2/5})\). Thus subtracting \(D_J\)
from any destination table within \(y^{12}\) of its cell means gives
a table in \(\mathcal W\). The hypergeometric variance bound \(O(n)\)
and Chebyshev's inequality give exceptional mass
\(O_{K,l}(n/y^{24})=O_{K,l}(n^{-1/5})\). Taking \(J=\varnothing\)
also bounds the mass discarded from the original layer.
See \src{proof/Window.lean\#L16}{Window.shift_mass} and \src{proof/LayerBound.lean\#L18}{LayerBound.transfer}.

For \(F(k)=\log(k!)\), when the four arguments lie within \(R\le u/2\)
of \(u>0\), telescoping in both directions gives
\[
 F(k+i+j)-F(k+i)-F(k+j)+F(k)
   =ij/u+O(|ij|R/u^2).
\]
Indeed the unit second differences are logarithms
\(\log((a+1)/a)\) between \(1/(a+1)\) and \(1/a\).
Apply this to \(-\log\mathcal P\), using the cell terms with positive
sign and margin terms with negative sign. The extra row does not move.
In the remaining terms \(u\) is of order \(n\), \(|ij|=O(n)\) and
\(R=y^{19}\), so each pair of increments gives
\(U(a,a')+O_{K,l}(n^{-1/20})\) uniformly on all intermediate translates.
For each new increment, telescope the
difference between applying it after all previous increments and
applying it at the original table, adding one mixed difference per
previous increment. For \(X\in\mathcal W\) this gives
\[
 \log\frac{\mathcal P_\mu(X)\prod_{i\in J}Y_{a_i}(X)}
               {\mathcal P_{\mu+|J|v}(X+D_J)}
 =\sum_{\substack{i<j\\i,j\in J}}U(a_i,a_j)+O_{K,l}(n^{-1/20}).
\]
The exponential of the pair sum is bounded at fixed \(K,l\).
Exponentiating and summing over the window now proves
\eqref{eq:central-transport} by the destination mass bounds.
The signed differences and the transport
are formalized in \src{proof/Curvature.lean\#L125}{Curvature.radius} and \src{proof/Transport.lean\#L68}{Transport.transport}.

\paragraph{Overlaps of two assignments.}
Set \(\lambda=\theta^4=K^{-1/4}\). We show that for each fixed integer
\(p\ge1\)
\begin{equation}\label{eq:central-overlap}
 \mathbb E_{a,a'}|e^{U(a,a')}-1|^p=O_{r,T,p}(\lambda^p).
\end{equation}
Fix \(a\) and the synchronization in \(a'\). By symmetry each allowed
row has conditional mean change \(v/[r(B-d)]\), and each excluded
row has zero change. Hence the conditional mean of \(U\) is
\[
 \frac{\|v\|^2}{rBL}\frac d{B-d}=O_{r,T}(\lambda).
\]
Here \(\|v\|=O_{r,T}(\sqrt n)\). Each row change divided by
\(\sqrt L\) has norm at most \(A_0=\sqrt{2}\,w/\sqrt L
=O_{r,T}(K^{-3/8})\).
With \(a\) and the synchronization of \(a'\) still fixed, expose
the group and internal placement of one free slot of \(a'\) at a time.
The successive conditional means of \(U\) form a Doob martingale.
To match the completions of two possible next choices, transpose
the two group names in the remaining assignment and replace the
current placement. This operation is reversible. At most \(2r\) rows
change, so the possible next conditional means differ by at most
\(4rA_0^2\). Thus, given the past, each martingale increment has
mean zero and lies in an interval of that length. Symmetrizing with
a conditionally independent copy and using \(\cosh u\le e^{u^2/2}\)
bounds its conditional exponential moment at \(z\) by
\(\exp(z^2(4rA_0^2)^2/2)\). With at most \(rK\) reveals, the sum of
squared lengths is \(O_{r,T}(K^{-1/2})=O_{r,T}(\lambda^2)\).
Iterating by the tower property and including the initial mean gives
\[
 \mathbb E e^{zU}\le
 \exp(C_1|z|\lambda+C_2 z^2\lambda^2)
 \quad(z\in\mathbb R),
\]
with constants independent of the conditioning. Hence the bound
also holds after averaging over \(a\) and the synchronization. With
\(|e^U-1|\le\lambda e^{|U|/\lambda}\) by convexity for
\(0<\lambda\le1\), the estimates at \(z=\pm p/\lambda\) give
\eqref{eq:central-overlap}. See \src{proof/Injection.lean\#L275}{Projection.overlap_mgf}
and \src{proof/Speed.lean\#L62}{Speed.uniform}.

\paragraph{Why a high moment helps.}
Expand \((\mathbb E_aY_a-1)^{2l}\) on \(\mathcal W\).
Equation~\eqref{eq:central-transport} replaces the term for each
subset \(J\) by the expected product over its pairs of
\(1+(e^{U(a_i,a_j)}-1)\), up to \(o_n(1)\). A graph using only a
proper subset of the \(2l\) vertices cancels, since toggling any
missing vertex in \(J\) reverses the sign. Every surviving graph therefore has at least \(l\)
edges. For a graph with \(p\) edges, H\"older's inequality and
\eqref{eq:central-overlap} bound the expectation of the absolute
product by \(O_{r,T,p}(\lambda^p)\), even for edges with common
vertices. Summing over finitely many graphs gives
\[
 \mathbb E_X\!\left[{\bf1}_{\mathcal W}
             (\mathbb E_aY_a-1)^{2l}\right]
 \le C_{r,T,l}\lambda^l+o_n(1).
\]
If \(\mathbb E_aY_a\ge1-\theta/2\), then
\(\overline R\ge (1-\theta/2)^2L_0/L_t\). The probability of failure
in the lemma is thus at most
\(2^{2l} C_{r,T,l}\theta^{2l}+o_n(1)\), including the discarded
window. Since \(l>8A\), this is at most \(K^{-A}\) in the required
order of limits. The corresponding finite bounds are
\src{proof/Graph.lean\#L71}{Graph.expansion}, \src{proof/RawTail.lean\#L16}{Finite.raw_tail} and
\src{proof/Envelope.lean\#L15}{Envelope.earlier}.
\end{proof}

\subsection{Charging the exceptions at corners}

\begin{proof}[Proof of Proposition~\ref{prop:central}]
Reject a whole skeleton if either
\begin{equation}\label{eq:central-reject}
 \overline R(x;g)<(1-\theta)L_0/L_t
 \qquad\text{or}\qquad
 P_*>(1+\theta)L_* .
\end{equation}
In the first test \(g\) is the tuple decoded from the skeleton.
The test is independent of the fill because earlier blocks avoid
all the current groups. The second compares two counts of the
skeleton. A rejected tile need not have a member at the low corner,
as the four-cube example illustrates. We will charge the collection
of tiles of the skeleton at once.

Put \(D=4K^{1/4}\sqrt b\) and \(\xi=\theta/(2r)\). For a single band
write \(a_i=\binom fi\), \(P=a_p\) at the pivot. If \(f-2k\le E\)
with \(E\ge0\), then
\[
 (P-a_k)(k+1)\le wEP .
\]
Indeed \((i+1)(a_{i+1}-a_i)=(f-2i-1)a_i\), and summing up to the
pivot proves the bound. Choose the upper endpoint if it is the pivot,
and the lower endpoint otherwise. In the latter case \(f-2k\le2w\).
The scales and the band bounds give
\[
 w(D+2w)\le \xi(k+1).
\]
To check this, \(w/\sqrt b=O_{r,T}(K^{-3/8})\) eventually, and
\(b\le16qk\), so the left side divided by \(k+1\) is
\(O_{r,T}(K^{-1/8})=o(\theta)\).
Thus the chosen endpoint contains at least \((1-\xi)P\) sets. If
its rank \(z\) satisfies \(f-2z\le D\), then
\(f-2k\le D+2w\) and the low endpoint also contains at least
\((1-\xi)P\) sets.

Choose these endpoints in all coordinates. Since
\((1+\theta)(1-\xi)^r\ge1\), the chosen corner contains at least
\(P_* /(1+\theta)\) words. If any chosen coordinate has
\(f-2z>D\), charge this corner. Otherwise \(L_*\ge P_* /(1+\theta)\),
so rejection requires the first test in \eqref{eq:central-reject}.
Charge the low corner in that case. These charges count actual
words without repetition at a fixed corner, since the skeleton can be
recovered from the word.

For the low corner use Lemma~\ref{lem:central-tail} with
\(A=3r+3\) and take the union over at most \(B^r\) group tuples.
For the other charge, on a uniform corner layer each letter count
in a specified block has hypergeometric law with mean
\(b/q+O_{r,T}(b/\sqrt n)\). Put \(\varepsilon=K^{1/4}/\sqrt b\).
The means for letters \(j\) and \(j-1\) differ by at most
\(2\varepsilon b\) eventually, since \(b\le n\). Thus an excess of
\(j\) over \(j-1\) greater than \(D=4\varepsilon b\) forces an upper
deviation of at least \(\varepsilon b\) in the first count or in the
complement of the second.

In either test let \(a\) be the number of eligible sites among all
\(n\), and set \(\mu=ab/n\), \(H=\lceil\mu+\varepsilon b\rceil\),
\(t=\lfloor\varepsilon b/4\rfloor\). Eventually
\(\varepsilon\le1\) and \(t\ge\varepsilon b/8\).
If the threshold is attainable, \(t\le H\le\min(a,b)\) and
\[
 \frac{ab}{n+1-t}\le\mu+2t\le\mu+\varepsilon b/2,\qquad
 H+1-t\ge\mu+3\varepsilon b/4 .
\]
The intersection estimate above (cf. \src{proof/CornerTail.lean\#L72}{Corner.pool_bound}) with \(s=n\), \(l=b\) bounds the
probability by
\[
 \left(\frac{\mu+\varepsilon b/2}{\mu+3\varepsilon b/4}\right)^t
 \le (1-\varepsilon/7)^t
 \le \exp(-\sqrt K/56),
\]
using \(\mu\le b\) and \(\varepsilon^2 b=\sqrt K\).
An unattainable threshold contributes zero. This gives a bound
of \(2\exp(-\sqrt K/56)\) for the two tests combined.
As in \src{proof/CornerPool.lean\#L10}{Corner.pool_scaled}, take the union over all
\(r^2B\) block and cut pairs before reading any markers. All corner
layer sizes are at most \(M\). By \src{proof/CornerApplication.lean\#L19}{Corner.application}, the
number of rejected tiles per cell is at most
\[
 (1+\theta)M\left(B^r K^{-3r-3}
            +2^r\,2r^2 B\,e^{-\sqrt K/56}\right).
\]
After summing over \(K^r\) cells this is at most \(\eta M/K^2\)
eventually. This use of the whole layer in both tests avoids any
assumption that the same tail estimates hold after fixing marker
values.

Use one permutation per irregular word and one per rejected tile.
Their total cost is at most \(2\eta M+\eta M/K^2\le\delta M\).
Keep the unrejected tiles containing a regular word. For any such
member, the two tests and \eqref{eq:central-raw} now give
\[
 \mathbb E_\sigma P(x\mid\sigma)\ \ge\
 \frac{\rho^{rK}(1-\beta)^{rK}}{\kappa_n}
 \frac{1-\theta}{1+\theta}\,
 \frac{K^{d-r} B^r}{(B)_d L_t}.
\]
The \(m^r\) from the initial fibre cancels the marker cost in
\(W_c\), and the \(L_0\) cancels against the earlier likelihood.
The first fraction tends to one at fixed \(K\). Choose \(K\) so the
second fraction exceeds \(1-\delta\), then \(n\) so their product
does too. Since \(L_t\le M\), this proves the claimed bound.
The formal assembly is \src{proof/CentralFinal.lean\#L41}{Central.central}. In the application
\src{proof/JointMarkCentral.lean\#L12}{Joint.with_stock} retains in addition the very same layout's
bound \(|U_{j,z}|\ge n^{3/20}\), needed for pairs of designations.
\end{proof}

\clearpage
\section{A single permutation for many tiles}\label{sec:joint}

Proposition~\ref{prop:central} concerns one prescribed tile.
We now test all tiles against the \emph{same} random orders.
The order in each block makes simultaneous hits compatible.
The orders in the marker rows make two prescribed hits unlikely.

\begin{lemma}[Joint law]\label{lem:joint}
Fix $r$, $T>0$ and $0<\delta<1$. For all sufficiently large $K$ and
then all sufficiently large $n$, the choices in
Proposition~\ref{prop:central} can be made so that the following holds
for every partition $c$ of the cuts. Let $V_c$ be its set of retained
tiles and $d$ its number of classes. There is a random subset
$F\subseteq V_c$ on a finite probability space such that
\begin{equation}\label{eq:joint-geometry}
  |F|\le K^d,\qquad
  \text{one permutation covers all the words in }\bigcup_{v\in F}v.
\end{equation}
For each tile $v\in V_c$ and each distinct pair $v,v'\in V_c$,
respectively, we have
\begin{equation}\label{eq:joint-incidence}
  \Pr(v\in F)=\frac{1}{D_c},\qquad
  \Pr(v,v'\in F)\le \frac{\lambda_n}{D_c},\qquad
  \lambda_n=\frac{10K(r+1)}{9n^{3/20}} .
\end{equation}
The geometric assertions hold for every outcome. Empty outcomes are
allowed.
\end{lemma}

\subsection{The experiment}

Keep the layout and orientation table of
Proposition~\ref{prop:central}. Each residue row $U_{j,z}$ has
at least $n^{3/20}$ sites
(\src{proof/JointMarkCentral.lean\#L12}{Joint.with_stock}).
For every $v\in V_c$
fix a regular member $x=x(v)$, its cell $t=t(v)$ and its offsets $u$,
so that $R_j(x)=\ell_j+t_jh+u_j$ and $0\le u_j\le w=h-1$.
All these choices precede the experiment.

Draw the common schedule $\sigma$ for $c$. Write $h_j(a)$ for its
prescribed marker hash at cut $j$ and band $a$, $0\le a<K$.
Choose a word $Y$ uniformly from
\[
  \mathcal I_\sigma=
  \{y:R_j(y)=\ell_j,\ H_j(y)=h_j(0)\ \text{for every }j\}.
\]
The normalization estimate ensures that this set is nonempty.
In each scheduled ordinary block $(j,a)$ and marker row $U_{j,z}$
the active sites are those carrying $j-1$ or $j$ in $Y$. Freeze
every remaining letter, including letters in unassigned blocks.
On active sites we record a word by the subset bearing $j-1$.
Given $\sigma,Y$, make the following choices independently across
all blocks and rows.

\paragraph{Ordinary blocks.}
In block $(j,a)$ write $f$ for the number of active sites and $k$
for the number bearing $j-1$ in $Y$. If $k+w>f$ in any block,
retain this start with its original probability and record no hits.
The formal proof truncates such a band at $f$ and rejects the start
in the hit test.
Otherwise use the prescribed orientation and the band $[k,k+w]$.
Draw one chain piece uniformly, then draw
independently a uniform $k$-subset of its first set and a uniform
$(k+w)$-superset of its last set. These two endpoints and all sets
of the piece are nested. Complete them uniformly to an order of the
$f$ sites having these sets as prefixes. Such orders exist by listing
successive differences. Their conditional probabilities sum to one,
so completing the order leaves the piece and endpoint law unchanged.
The initial word supplies $k$ but the sampled lower endpoint may
differ from the original $k$-set.

\paragraph{Marker rows.}
In $U_{j,z}$ let $X$ be the initial smaller-letter set among the $f$
active sites. Choose a uniformly random order of the active sites.
Let $S_e$ be $X$ together with the first $e$ sites outside $X$ in
this order. At band $a$ read $S_{e_{j,z}(a)}$, where
\[
 e_{j,z}(a)=
 \#\{0\le b<a:h_j(b+1)-h_j(b)=z\}.
\]
Every transition consumes one site in the row indicated by its
increment. If any row lacks enough sites to make \emph{all} the
transitions through band $K-1$, record no hits, even at earlier
bands. Thus failures keep their original probability mass.

\paragraph{The event $E_v$.}
Require that $t$ synchronize and that the blocks and seeds decoded
from $x$ at its current bands agree with $\sigma$. Require also
that $x$ have the same active sites and frozen letters as $Y$,
and that its smaller-letter sets on the marker rows be exactly the
sets just read at $a=t_j$. For the smaller-letter set $A$ of $x$
in each ordinary block $(j,a)$ impose the following tests, using
that block's initial count $k$.
\[
\begin{array}{ccl}
 \text{band} & |A| & \text{test}\\ \hline
 a<t_j & k+w & A\text{ is the sampled upper endpoint}\\
 a=t_j & k+u_j & A\text{ belongs to the sampled piece}\\
 a>t_j & k & A\text{ is the sampled lower endpoint}
\end{array}
\]
These conditions define $E_v$ on successful draws. They explain the
extra unit in the cell length $h=w+1$. At cut $j$ the ordinary blocks
contribute $t_jw+u_j$ to the increase in rank. The marker rows add
$t_j$ more, and the increments in the hash telescope to
$h_j(t_j)-h_j(0)$. Declare all events false on failed draws or outcomes
of zero original mass. The law is normalized by successive summation
over completions, initial words and schedules (\src{proof/JointMeasure.lean\#L54}{Joint.total}).

\subsection{Comparison with the one-tile calculation}

Put $m_v=\Pr(E_v)$. We claim that
\begin{equation}\label{eq:joint-lower}
  m_v\ \ge\ \mathbb E_\sigma P(x(v)\mid\sigma)\ \ge\ 1/D_c .
\end{equation}
There is a distinction between the two tests. The local term requires
the \emph{entire} hash triple to agree at each cut, including the
permutation of a follower. The event $E_v$ tests synchronization and
agreement of the assigned blocks and seeds. Full agreement implies
this latter test because the leader assigns the blocks in its class.
We need only this direction.

For the first inequality fix a schedule with $P(x\mid\sigma)>0$.
The slots at $t$ are synchronized and exposing the entries at
$(j,t_j)$ gives exactly the group, permutation and seed read from $x$. Keep the synchronization maps,
the injection on the other slots and all noncurrent permutations and
seeds fixed. Restoring the decoded entries now recovers $\sigma$.
Thus the local calculation uses the same block assignment, seeds
and history $h_j(a)$ even for $a\ne t_j$. In particular it averages
over the same $\mathcal I_\sigma$. These identifications are the
content of \src{proof/JointSchedule.lean\#L34}{Joint.accepted} and \src{proof/JointScheduleHash.lean\#L33}{Joint.accepted_block}.

To justify this exposure under the original schedule law, adjoin
an independent uniform vector of permutation and seed pairs, one
pair per cut, before conditioning on agreement. Swap
each pair with the entry at $(j,t_j)$ of its cut $j$. This involution
preserves the uniform product measure. The vector now holds the entries
tested for agreement. On agreement the local calculation puts the
decoded pairs back at the current positions, so the unused auxiliary
draws contribute a factor of one (\src{proof/SharedSwap.lean\#L19}{Shared.involution},
\src{proof/SharedWorld.lean\#L28}{Shared.observed}). This exchange computes the probability for
one fixed target under the common law. It does not change the
schedule used to test other targets.

Now fix $Y$ in that fibre. An infeasible band, incompatible active
sites, a discrepancy at a frozen site or a wrong starting count gives
zero in both tests.
Otherwise the active sets agree as sets of physical positions.
Consequently the same orientation table and seed give the same
oriented pieces. The required starting count in a block can also
be read backwards from the displayed table by subtracting $w$,
$u_j$ or $0$ from $|A|$. This recovers exactly $k$.
Summing out the completed order therefore gives the local block
probability in each of the three cases.

For a marker row write $e=e_{j,z}(t_j)$ and
$g=e_{j,z}(K-1)-e$. Let $A$ be the prescribed smaller-letter set
there. Given $\sigma,Y$, the probability of reading $A$ and having
enough reserve is
\[
 \begin{cases}
 \displaystyle\binom{f-|X|}{e}^{-1},
    & X\subseteq A,\ |A|=|X|+e,\ |A|+g\le f,\\
 0,&\text{otherwise}.
 \end{cases}
\]
The relative order outside $X$ is uniform. This is exactly the
law of the successive moves in the local computation, including
the survival test (\src{proof/JointMarkLaw.lean\#L69}{JointMark.law}). Multiplying conditional
probabilities and averaging over $Y$ proves equality on this
schedule. Where the local term vanishes, nonnegativity suffices.
Thus $\Pr(E_v\mid\sigma)\ge P(x\mid\sigma)$ on every schedule
of positive mass. Averaging proves the first inequality of \eqref{eq:joint-lower}
(\src{proof/JointRead.lean\#L20}{Joint.read_price}, \src{proof/JointValue.lean\#L42}{Joint.pay_le}). The second is
the bound $1/D_c$ in Proposition~\ref{prop:central}.

\subsection{Why all hits fit one permutation}

First pass from a successful representative to its entire tile.
In a current block the tile's lower rank is $|A|-u_j=k$. Its
active sites and its orientation agree with those of the draw.
Changing the representative within the tile preserves the current
piece at every cut and changes only the position within that
piece. All marker sets and all noncurrent blocks stay fixed.
Thus the same draw passes the tests for every member at its own
offsets (\src{proof/JointPropagate.lean\#L29}{Joint.propagate}). Only the representative needed
to be regular.

Write $C_j(x)=\{i:x_i<j\}$. Compare any two words covered by the
preceding tests in a fixed draw. For a fixed $j$, put their pairs
$(t_j,u_j)$ in lexicographic order. In each block $(j,a)$ the
prefix length in the completed order is
\[
 k+w\,\mathbf 1_{\{a<t_j\}}+u_j\,\mathbf 1_{\{a=t_j\}} .
\]
It is nondecreasing in this order, as is every marker count
$e_{j,z}(t_j)$. Sites assigned to other cuts have constant membership
in $C_j$. Hence the two $j$th cut sets are nested. For $j<j'$ we
even have $C_j(x)\subseteq C_{j'}(x')$ for any two such words,
since letters at a site differ by at most one. All cut sets in
the entire draw therefore form one chain. Ordering the successive
differences gives the required permutation (\src{proof/JointNestPath.lean\#L12}{Joint.one_order}).

There is at most one hit tile in a given cell. Indeed, $\sigma$
and the cell determine the current blocks. Within each such block,
$Y$ fixes the active sites, their number $f_j$ and the lower rank
$k_j$. Each hit tile contains a word at the simultaneous
pivot ranks
\[
 R_j=\ell_j+t_jh+
 \bigl(\max\{k_j,\min\{k_j+w,\lfloor f_j/2\rfloor\}\}-k_j\bigr).
\]
A permutation determines a unique word at given cumulative ranks,
so two such tiles would share their pivot word. Tile disjointness
forces equality (\src{proof/JointPivotWord.lean\#L36}{Joint.pivot_unique}). Finally, each class
leader can choose any of $K$ indices, and the synchronization
bijections then determine its followers. There are $K^d$ possible
cells (\src{proof/JointScheduleSync.lean\#L38}{Joint.synchronized_count}). This proves
\eqref{eq:joint-geometry} for the unthinned family.

\subsection{A directional bound on pairs}

Distinct tiles of the same cell cannot occur together. For different
cells $t,t'$ choose a coordinate $j$ on which they differ, interchanging
$v,v'$ if necessary so that $t_j<t'_j$. This choice is made before
sampling. No ordering of the other coordinates is needed. For example,
with two cuts and a follower that interchanges bands $0$ and $1$,
the synchronized cells $(0,1)$ and $(1,0)$ have opposite orders at
the two cuts.

Fix $\sigma,Y$ and all ordinary block draws. Since
$\sum_z e_{j,z}(a)=a$, there is a residue $z$, possibly depending on
$\sigma$, such that
\[
  e=e_{j,z}(t_j)<e'=e_{j,z}(t'_j)<K .
\]
In this row let $A,A'$ be the two prescribed smaller-letter sets.
If both tests can pass, $A\subsetneq A'$ and $|A'|-|A|=e'-e$.
Fix one site in $A'\setminus A$. Conditional on the first test,
the $f-|A|$ sites outside $A$ are still exchangeable. Swapping two
of them preserves $X$, the first checkpoint and the reserve test.
Exactly $e'-e$ of them appear by the second checkpoint. The chosen
site must be one of these, an event of conditional probability
$(e'-e)/(f-|A|)$. The other rows are independent given the fixed
data. Keeping the first test in each and discarding the second
there can only increase the joint probability.

The denominator is the number of sites bearing the larger letter
$j$ in this residue row of the first representative. Regularity and
the row bound give
\[
 f-|A| \ \ge\ \frac{9}{10q}|U_{j,z}|
             \ \ge\ \frac{9}{10q} n^{3/20}.
\]
Thus for each fixed choice of schedule, start and ordinary block
draws the pair probability is at most $\lambda_n$
times the first probability. This also holds when the first event
is impossible. Averaging, with the same first tile throughout, gives
\begin{equation}\label{eq:joint-direction}
  \Pr(E_v\cap E_{v'})\le\lambda_n m_v .
\end{equation}
See \src{proof/JointMarkSite.lean\#L74}{JointMark.joint_le}, \src{proof/JointMarkCapacity.lean\#L44}{Joint.capacity} and
\src{proof/JointMarkAverage.lean\#L32}{Joint.designate_pair_le}.

\subsection{Equalizing the probabilities}

Give each $v$ a coin of success probability $1/(D_c m_v)$, permissible by
\eqref{eq:joint-lower}. Toss the coins independently of one another
and of the original draw. Put $v$ in $F$ exactly when $E_v$ occurs
and its coin succeeds. This preserves the geometric assertions
and gives every tile marginal $1/D_c$. In the pair estimate keep
only the first coin condition. By \eqref{eq:joint-direction},
\[
 \Pr(v,v'\in F)\le
 \frac{\Pr(E_v\cap E_{v'})}{D_c m_v}
 \le\frac{\lambda_n}{D_c}.
\]
This proves Lemma~\ref{lem:joint} (\src{proof/JointPairs.lean\#L31}{Joint.equalize},
\src{proof/JointFinal.lean\#L39}{Joint.simultaneous}). In particular
$|V_c|/D_c=\mathbb E|F|\le K^d$, and $\lambda_n\to0$ at fixed
$r,K$. The order of limits matters here since the bound on $|F|$
also depends on $K$.

\section{Rounding a weighted cover}\label{sec:rounding}

Fix a vertex with inclusion probability $1/D$. If we draw a Poisson
number of independent samples with mean $D$, this vertex is still
uncovered with probability $e^{-1}$.  To get close to cost $D$ while
covering every vertex, we sample in small rounds.  After each round we
redistribute the remaining weight among sets contained in the uncovered
part.  The pair estimate from the preceding section controls the cost of
restoring unit weight at every surviving vertex.

The lemma below is the unit-degree case of Kahn's covering theorem
as stated in~\cite[Theorem 1.2]{kk}. Take $k=\max\{2,s_0\}$ in that
theorem. Give outcome $\omega$ weight $D\mu(\omega)$ and sum the
weights of outcomes with the same edge. The total weight is $D$,
the vertex degrees are one and the pair weights are at most $\kappa_*$.
Discarding the empty edge can only reduce the total weight.
Choose one outcome for each edge of the resulting cover.
We include the direct proof used in Lean to make the dependence on
edge size explicit.

\begin{lemma}[Finite weighted rounding]\label{lem:rounding}
For every integer $s_0\geq 0$ and every $\delta>0$ there is a
$\kappa_*>0$ with the following property.  Let $\mu$ be a probability
distribution on a finite set $\Omega$, and let
$B_\omega\subseteq V$ have size at most $s_0$, where $V$ is finite.
Suppose $D>0$ and
\[
  \Pr_\mu(v\in B_\omega)=\frac1D \quad(v\in V),\qquad
  \Pr_\mu(u,v\in B_\omega)\leq\frac{\kappa_*}{D}
       \quad(u,v\in V,\ u\ne v).
\]
Then some $X\subseteq\Omega$ satisfies
$\bigcup_{\omega\in X} B_\omega=V$ and $|X|\leq (1+\delta)D$.
\end{lemma}

\begin{proof}
Give each outcome weight $w_\omega=D\mu(\omega)$ and adjoin one
auxiliary singleton of weight zero for each vertex.  Write $E$ for the
enlarged index set and put $s=s_0+1$.  Every edge $B_i$, $i\in E$, has
size at most $s$.  Equal sets with different indices are allowed.

\smallskip
\noindent\emph{The state of a round.}
Let $S\subseteq V$ be the vertices still uncovered.  We use nonnegative
weights $w_i$ of sum $W$ such that
\begin{equation}\label{eq:round-state}
  \sum_{i:\,v\in B_i} w_i=\mathbf 1_{\{v\in S\}},\qquad
  \sum_{i:\,u,v\in B_i} w_i\leq\kappa\quad(u\ne v).
\end{equation}
In particular every edge of positive weight lies in $S$.  Initially
$S=V$, $W=D$ and $\kappa=\kappa_*$.  At every stage, counting incidences
gives $|S|=\sum_i |B_i|w_i\leq sW$.

Fix $\tau>0$ and $\rho>e^{-\tau}$.  We claim that for all sufficiently
small $\kappa\geq 0$, depending only on $s,\tau,\rho$, and for each
$C\geq 0$, one can choose a set $X$ of indices and weights $b_i$ on the
same edge family such that
\begin{equation}\label{eq:round-step}
   |X|+C\sum_i b_i\leq(\tau+C\rho)W.
\end{equation}
The new weights satisfy \eqref{eq:round-state} with
$S$ replaced by $Y=S\setminus\bigcup_{i\in X}B_i$ and $\kappa$
replaced by $e^{\tau s}\kappa$.  The coefficient $C$ will be an upper
bound on the cost of completing the cover per unit of remaining weight.

\smallskip
\noindent\emph{The sampling law.}
Include each index $i$ in $X$ independently with probability
$1-e^{-\tau w_i}$.  For $A\subseteq S$ put
$L(A)=\sum_{i:\,B_i\cap A\ne\varnothing}w_i$.  Then
\begin{equation}\label{eq:round-survival}
  \mathbb E|X|\leq \tau W,\qquad
  \Pr(A\subseteq Y)=e^{-\tau L(A)},\qquad
  |A|-|A|^2\kappa\leq L(A)\leq |A|.
\end{equation}
Indeed, survival requires omitting all edges meeting $A$.  To bound
their total weight, sum the degrees over $A$.  An edge meeting $A$ in
$k\geq 1$ points contributes an excess of $(k-1)w_i$ over its
contribution to $L(A)$.  Charge this to its $k(k-1)$ ordered pairs in
$A$ and apply \eqref{eq:round-state}.

Each active vertex survives with probability $p=e^{-\tau}$.  An edge
of size $b$ and positive weight survives with probability close to $p^b$
when $\kappa$ is small.  To bring its mean contribution back to the
scale $p$, assign the provisional weights
\[
   a_i=w_i e^{\tau(|B_i|-1)}\mathbf 1_{\{B_i\subseteq Y\}}.
\]
Writing $U=\exp(-\tau+\tau(2s)^2\kappa)$, we obtain from
\eqref{eq:round-survival} that $p w_i\leq\mathbb E a_i\leq U w_i$.

\smallskip
\noindent\emph{The surviving degree.}
For $v\in V$ let $d_v=\sum_{i:\,v\in B_i}a_i$ and
$t_v=\mathbf 1_{\{v\in Y\}}$.  Fix $v\in S$.  We have $\mathbb E d_v\geq p$.
To estimate the second moment take two positive-weight edges through $v$
and put $k=|B_i\cap B_j|$.  Both survive precisely when their union
survives.  Since $|B_i\cup B_j|\leq 2s$, we have
\begin{align*}
  \mathbb E(a_i a_j)
   &=w_iw_j\exp\!\bigl(\tau(|B_i|+|B_j|-2-L(B_i\cup B_j))\bigr)\\
   &\leq U w_iw_j e^{\tau(k-1)} .
\end{align*}
The extra factor is one when the intersection consists of $v$ alone.
The remaining ordered pairs have small total weight.  Indeed,
\[
 \sum_{\substack{i,j:\,v\in B_i\cap B_j\\ |B_i\cap B_j|>1}} w_iw_j
 \ \leq\
 \sum_{i:\,v\in B_i} w_i
 \sum_{u\in B_i\setminus\{v\}}\ \sum_{j:\,u,v\in B_j} w_j
 \ \leq\ s\kappa .
\]
This includes the diagonal $i=j$ whenever $|B_i|>1$.  The sum of
$w_iw_j$ over all ordered pairs through $v$ is one.  Thus
$\mathbb E d_v^2\leq U+Ue^{\tau s}s\kappa$.

The correct target degree is the random variable $t_v$.  As
$d_vt_v=d_v$ and $\mathbb E t_v^2=p$, we obtain
\begin{equation}\label{eq:round-error}
   \mathbb E(d_v-t_v)^2
   =\mathbb E d_v^2-2\mathbb E d_v+p
   \leq U+U e^{\tau s}s\kappa-p.
\end{equation}
Outside $S$ both degrees vanish.  Put $R=\sum_{v\in V}|d_v-t_v|$.
If the right side of \eqref{eq:round-error} is at most $\eta^2$ with
$\eta>0$, then Cauchy--Schwarz gives
\[
    \mathbb E R\leq\sum_{v\in S}\sqrt{\mathbb E(d_v-t_v)^2}
                   \leq\eta |S|\leq s\eta W.
\]
Controlling this sum allows us to correct even a large error at an
individual vertex.

\smallskip
\noindent\emph{Restoring the degrees.}
For each draw put $f_v=1/\max\{1,d_v\}$ and replace $a_i$ by
$u_i=a_i\prod_{v\in B_i} f_v$.  The resulting degree $d'_v$ is at
most $t_v$, since $d'_v\leq f_vd_v$ and $d_v=0$ off $Y$.
The inequality $1-\prod f_v\leq\sum(1-f_v)$ gives
\[
  \sum_i(a_i-u_i)\leq\sum_v (1-f_v)d_v\leq R.
\]
Removing that much weight decreases the sum of degrees by at most $sR$.
Hence $\sum_v(t_v-d'_v)\leq (s+1)R$.  Add $t_v-d'_v$ to the auxiliary
singleton at $v$.  The resulting weights $b_i$ have the required degrees
and satisfy
\[
    \sum_i b_i\leq H(X):=\sum_i a_i+(s+1)R.
\]
The passage from $w_i$ to $a_i$ increases a weight by at most a factor
$e^{\tau s}$.  Trimming can only reduce the weight on a distinct pair,
and singleton additions leave it unchanged.

Take $\eta=(\rho-p)/(s(s+1)+1)$.  At $\kappa=0$ we have $U=p$,
the bound in \eqref{eq:round-error} vanishes and
$U+s(s+1)\eta<\rho$.  Continuity therefore gives $\kappa_0>0$ such
that for $0\leq\kappa\leq\kappa_0$ the error bound is at most $\eta^2$
and $\mathbb E H(X)\leq (U+s(s+1)\eta)W\leq\rho W$.
Averaging the single quantity $|X|+CH(X)$ proves
\eqref{eq:round-step}.  This choice of $X$ may depend on $C$.

\smallskip
\noindent\emph{Finishing in finitely many rounds.}
Set
\[
    \tau=\delta/4,\qquad a=1+2\tau,\qquad
    \rho=\frac{1+\tau}{a}.
\]
Then $\tau+a\rho=a$ and
$e^{-\tau}\leq(1+\tau)^{-1}<\rho<1$, since $(1+\tau)^2>a$.
Define
\[
   C_m=a+s\rho^m,\qquad
   h_0=1,\qquad h_{m+1}=\min\{\kappa_0,h_m e^{-\tau s}\}.
\]
We claim that if $\kappa\leq h_m$ the active set has a cover of size at
most $C_mW$.  At $m=0$ the auxiliary singletons suffice, since
$|S|\leq sW$.  For the induction step apply \eqref{eq:round-step}
with $C=C_m$ and $\kappa\leq h_{m+1}$.  The new pair bound is at most
$h_m$, so the induction hypothesis covers $Y$ using at most
$C_m\sum_i b_i$ further indices.  Taking the union gives the bound
$(\tau+C_m\rho)W=C_{m+1}W$.

Choose a finite $m$ with $s\rho^m<\delta/2$ and set $\kappa_*=h_m$.
The initial weight is $D$, and $C_m\leq 1+\delta$.  Each vertex occurs
in an original edge because its original incidence probability is
positive.  Replace each selected auxiliary singleton by any such edge
and discard duplicates.  The resulting cover has the asserted size.
\end{proof}

\subsection{Covering the central grid}

For a partition $c$ of the $r$ cuts with $d$ classes, take the retained
tiles $V_c$ as vertices and the realizations of $F$ in
Lemma~\ref{lem:joint} as edges.
A single permutation covers every word in every tile of each edge.
Apply Lemma~\ref{lem:rounding} with $s_0=K^d$ and $D=D_c$.
The pair condition holds as soon as
\[
   \lambda_n=\frac{10K(r+1)}{9n^{3/20}}\leq \kappa_*(K^d,\delta).
\]
For fixed $K$ the right side is a positive constant.  There are
finitely many partitions, so one threshold in $n$ suffices for all
of them.  The proof gives no uniform lower bound on
$\kappa_*(K^d,\delta)$ as $K$ grows.

For each $c$ choose witnessing permutations for the selected edges.
Their number is at most $(1+\delta)D_c$, with
$D_c=M p_c/(1-\delta)$. Taking their union over $c$
and adding the permutations for the exceptional grid words gives a
family $\mathcal A$ covering the entire grid, with
\[
    |\mathcal A|\leq \delta M+
       \frac{1+\delta}{1-\delta}M\sum_c p_c .
\]
With $\delta=\min\{\gamma/10,1/4\}$ and $\sum_c p_c\leq 1+\delta$,
the remaining allowance for the exterior is at least $\delta M$, since
\[
    |\mathcal A|+\delta M
    \leq \left(2\delta+\frac{(1+\delta)^2}{1-\delta}\right)M
    \leq (1+10\delta)M\leq (1+\gamma)M .
\]

\smallskip
\noindent\emph{Formal correspondences.}
In the \lean{Dasef} namespace, \src{proof/NibbleVariance.lean\#L18}{Nibble.variance} gives
\eqref{eq:round-error}, \src{proof/NibbleRepair.lean\#L12}{Nibble.repair} restores the degrees and
\src{proof/NibbleOne.lean\#L13}{Nibble.one_step} proves \eqref{eq:round-step}.
The iteration and removal of auxiliary singletons give
\src{proof/Nibble.lean\#L11}{Nibble.rounding}.  The application uses \src{proof/JointRound.lean\#L39}{Joint.thresholds},
\src{proof/JointRound.lean\#L24}{Joint.cover} and \src{proof/JointGrid.lean\#L28}{Joint.grid}.

\section{Covering words outside the central grid}\label{sec:outer}

A uniform random word is unlikely to be far from its mean ranks.
The difficulty is that the number of words is of
order $n^{r/2}M$. We must recover a factor of order $\sqrt n$ in each
coordinate when charging permutations to tail words. We do so using
the ranks close to the most numerous rank of each truncated cube.

\begin{lemma}\label{lem:outside}
For fixed $r$ and $\delta>0$ there exists $T>0$ such that, for all
sufficiently large $K$ and then all sufficiently large $n$, at most
$\delta M$ permutations cover every word outside the grid of
Section~\ref{sec:central}.
\end{lemma}

\begin{proof}
Take $r\ge1$, $n\ge q$ and $U\ge0$. Put $c_j=jn/q$ and let
$H_U$ be the set of words with
$|R_j-c_j|>U\sqrt n$ for some $j$. We first establish the estimates
\begin{equation}\label{eq:tail}
 |H_U|\le q^n q\exp(-U^2/(4q)),\qquad
 q^n\le C n^{r/2} M,
\end{equation}
where $C$ depends only on $r$. Indeed, if every letter occurs at least
$(n-U\sqrt n)/q$ times, the excesses above this threshold are
nonnegative and sum to $U\sqrt n$. The corresponding excesses at the
mean have the same property. Any partial sums therefore differ by
at most $U\sqrt n$. The standard binomial lower-tail bound for a
single letter, weakened to $\exp(-U^2/(4q))$, and a union bound give
the first estimate (for $U>\sqrt n$ the tail is empty).
Choose $U_0$ so this probability is at most $1/2$. At least half
the words occupy at most $(2U_0\sqrt n+2)^r$ distinct rank vectors,
each holding at most $M$ words. This proves the second estimate
with $C=2(2U_0+2)^r$.

\smallskip
\noindent\emph{An auxiliary layout.}
Use the ordinary blocks and markers of Section~\ref{sec:central}
at width parameter $1$ with a sufficiently large fixed auxiliary
number $K_0$ of bands. Allow $\eta_0=\delta/4$ for each of the two
global tests. Neither requires grid membership, so the two tests
together cost at most $\delta M/2$ orderings, one per exceptional word
(\src{proof/GrossReady.lean\#L32}{Gross.prepare}). Write $B_0=\lceil K_0^{5/4}\rceil$.
At fixed $K_0$ the block size is $b\sim n/(rB_0)$. We test the
letter counts in every ordinary block before decoding the markers.
Hence at cut $j$ the selected block in any passing word has
$f_j\ge 2(1-1/y)b/q$ free sites, counting the two movable letters.
In particular $n\le 2rB_0 b$ and $b\le4q f_j$
(\src{proof/OuterFit.lean\#L31}{Outer.bands}). This layout depends on $r,\delta$, and its scale
does not depend on the final $T$ or $K$.

Put $D_0=8rB_0q$, $a=100D_0$, $A=2a$ and
$L=\lfloor\sqrt n/a\rfloor$. Since $n\le D_0 f_j$,
for sufficiently large $n$ we have
\begin{equation}\label{eq:distance}
 1\le L\le \sqrt n\le A L,\qquad 100 L^2\le f_j\quad(1\le j\le r).
\end{equation}

\smallskip
\noindent\emph{One side of the tail.}
Fix a cut $j$ and consider, for example,
$R_j>c_j+(U+1)\sqrt n$. Group the remaining words on this side
by their skeletons, now omitting any cell label. Marker residues
determine the selected blocks. Resetting the free sites to the higher
letter leaves these residues unchanged. Consequently the skeleton
can be read back from every filling, including fillings failing the
regularity tests. Distinct skeletons have disjoint sets of fillings.

For a fixed skeleton write $x^0$ for its reset word and $z_i$ for the
subset filled with the lower letter at cut $i$. Then
$R_i(x^0[z])=R_i(x^0)+|z_i|$, since moves at another cut do not
change $R_i$. Enlarge the family to all fillings on this side,
dropping the regularity tests. Now the allowed sizes form a product.
At cut $j$ take the nonempty integer interval
\[
 \{k\in\{0,\ldots,f_j\}: R_j(x^0)+k>c_j+(U+1)\sqrt n\}.
\]
It contains the size in the original passing word. At every other cut
use the full interval. At cut $i$ let
$p_i$ be the projection of $\lfloor f_i/2\rfloor$ to its interval.
The symmetric chains meeting the interval are counted by
$\binom{f_i}{p_i}$. Each tuple of such chains has a single permutation
witness, by the nesting argument in Section~\ref{sec:central}.
Thus this skeleton needs at most $\prod_i\binom{f_i}{p_i}$
permutations.

\smallskip
\noindent\emph{A comparison in the full cube.}
For any $0\le p\le f$ let
$\mathcal N(f,p)=\{z\subseteq[f]:\lvert |z|-p\rvert\le L\}$.
We claim
\begin{equation}\label{eq:cube}
              L\binom fp\le 2|\mathcal N(f,p)|\qquad(f\ge100L^2).
\end{equation}
By reflection take $p\le\lfloor f/2\rfloor$. For
$k+1\le\lfloor f/2\rfloor+L$ the consecutive ratio
$(f-k)/(k+1)$ is at least $1-1/(2L)$, since
$(f/2-L)/(f/2+L)\ge1-1/(2L)$ under our size assumption.
For $0\le d\le L$ we obtain
$\binom f{p+d}\ge(1-d/(2L))\binom fp$.
Summing the first $L$ terms proves~\eqref{eq:cube}.

The comparison uses the full cube even when the original interval is
short. Every word counted by $\prod_i|\mathcal N(f_i,p_i)|$ lies in
$H_U$. Indeed, the pivot at cut $j$ was on the chosen side and a
move of at most $L\le\sqrt n$ leaves it in the relaxed tail. The read-back property
makes all these words distinct across skeletons on that side. Thus
the family $P_{j,+}$ obtained by summing over its skeletons $s$ satisfies
\[
 L^r |P_{j,+}|
 \le 2^r \sum_s\prod_i |\mathcal N(f_{s,i},p_{s,i})|
 \le 2^r |H_U|.
\]
Reversing the inequality for $R_j$ proves the same bound for the
lower side. No disjointness between sides is needed.

\smallskip
\noindent\emph{Choose the window.}
Sum over the $2r$ sides. By~\eqref{eq:tail} and~\eqref{eq:distance}
their cost is bounded by
\[
        (2r)2^r C A^r q \exp(-U^2/(4q))M.
\]
Choose $U$ so this is at most $\delta M/2$.
Set $T=U+2$. For the final grid, any rank below $\ell_j$ is
less than $c_j-T\sqrt n$. A rank at least $\ell_j+Kh$ exceeds
$c_j+T\sqrt n-(K+1)$. At fixed $K$ we eventually have
$\sqrt n\ge K+1$, so these tails include every exterior word.
The exceptional words were paid for just once, giving the stated
budget. In Lean the comparisons are \src{proof/OuterTailSmall.lean\#L10}{Outer.concentration},
\src{proof/OuterCube.lean\#L35}{Outer.cube}, \src{proof/HullRead.lean\#L105}{Hull.fill_injective} and \src{proof/Outer.lean\#L37}{Outer.exterior}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Given $\gamma>0$, take $\delta$ as in Section~\ref{sec:intro} and
choose $T$ by Lemma~\ref{lem:outside}. Now fix $K$ sufficiently large
for the partition sum and the central and exterior constructions.
For all sufficiently large $n$ the bound from
Section~\ref{sec:rounding} and the exterior budget give a cover of
all words, hence of all strict flags, with
\[
   1\le\frac{N(n,r)}M\le
   2\delta+\frac{(1+\delta)^2}{1-\delta}\le1+\gamma .
\]
The first inequality is~\eqref{eq:lower}. Since $\gamma$ is arbitrary,
the ratio tends to one.
\end{proof}

\clearpage
\section{Reading the formal statement}\label{sec:formal}

For a direct check of the question being answered, start with
\src{proof/ExplicitRatio.lean}{ExplicitRatio.lean}. The numerator minimizes over finite families
of finite chains. In ordinary notation the covering clause reads
\[
   \forall f:[r]\to 2^{[n]},\qquad
     f\text{ strictly increasing}\ \Longrightarrow\
       \exists C\in\mathcal Q\ \forall i\in[r],\ f(i)\in C.
\]
Thus one member of $\mathcal Q$ contains the entire flag. The
denominator maximizes a multinomial over vectors summing to $n$ with
strictly positive interior entries. The numerator and denominator
are written as an infimum and a supremum of natural numbers.
\src{proof/FlagLimitChains.lean\#L48}{FlagLimit.chain_attained} and \src{proof/FlagDenominator.lean\#L21}{FlagLimit.largest_eq}
justify the extrema for the eventual range $n\ge r+1$.
Two separate checks, \src{checks/FiniteCover.lean\#L15}{Review.coverSize_isLeast} and
\src{checks/FiniteRange.lean\#L53}{Review.largestLayer_max}, verify attainment for the entire
finite range $1\le r\le n+1$. The latter maximum is positive
throughout that range. The proofs of \src{checks/FiniteBounds.lean\#L48}{Review.finite_bounds}
and \src{checks/FiniteBounds.lean\#L62}{Review.cover_boundary} give $M(n,r)\le N(n,r)\le n!$
and equality at $r=n+1$. Only $n$ tends to infinity in the limit.

For the formulation in~\cite[Definition 1.1]{np}, let $P$
be an unordered set of $r$ pairwise comparable subsets. Distinct
members have distinct cardinalities, so listing the members by
increasing cardinality gives a strictly increasing sequence.
Conversely the image of any such sequence has exactly $r$ elements.
In either description the same $C$ must contain every member.
Thus each candidate family passes the two tests together or fails
both. In the verification supplement, \src{checks/Unindexed.lean\#L11}{Review.coverage_iff}
proves this for each family, and \src{checks/Unindexed.lean\#L70}{Review.unindexed_eq} then
identifies the two minima for every $r,n$. Both arguments use
Mathlib alone.

The formal proof
of the upper bound passes through the word-cover statement
\src{proof/Outer.lean\#L48}{Outer.all_flags}. For each family, \src{checks/WeakFlags.lean\#L9}{Review.strict_iff_weak}
shows that repeated cuts do not change the covering condition.
For permutations, \src{checks/WeakFlags.lean\#L49}{Review.strict_iff_words} connects the exact
word predicate to strict coverage, and \src{checks/WeakFlags.lean\#L66}{Review.coverage_range}
verifies the boundary $r\le n+1$. The chain and permutation minima agree by
\src{proof/FlagLimitChains.lean\#L56}{FlagLimit.chain_eq}. The final theorem is
\src{proof/ExplicitRatio.lean\#L9}{FlagLimit.explicit_ratio}.

For a formulation with no division, see \src{checks/FiniteBounds.lean\#L69}{Review.concrete_cover}.
Fix $r\ge2$ and $\varepsilon>0$. For every sufficiently large $n$,
it gives an admissible maximizing profile $a$ and a single family
$\mathcal Q$ covering all $r$-flags, with
\[
 \binom{n}{a_0,\ldots,a_r}\ \le\ |\mathcal Q|\ \le\
 (1+\varepsilon)\binom{n}{a_0,\ldots,a_r}.
\]
Indeed, take an attaining family of minimum size. The left inequality
is~\eqref{eq:lower} and the right follows from convergence of the
ratio and positivity of the maximum. This is an existence statement.
It gives no algorithm for finding the family efficiently.

\paragraph{Scope of verification.}
Reproduction instructions accompany the
\href{\repo/releases/tag/v1}{versioned proof sources}.
The limit appears in \src{proof/ExplicitRatio.lean}{proof/ExplicitRatio.lean}.
The supplement pins Lean 4.34.0 and the Mathlib revision.
Its verification script compiles the proof, checks the axiom lists and
replays project declarations against the imported libraries using the
same kernel. The replay omits two generated partial helpers and
checks that the verified safe declarations do not depend on them.

The modules \src{checks/Question.lean}{checks/Question.lean} and
\src{checks/Unindexed.lean}{checks/Unindexed.lean} state the ordered
and unordered versions of the question without importing the proof.
The declaration \src{checks/Seal.lean\#L5}{Review.certified} in
\src{checks/Seal.lean}{checks/Seal.lean} requires both limits together.

The dependencies of this combined statement were replayed locally with
\href{https://github.com/digama0/lean4lean}{Lean4Lean} and the exported proof was checked
with the Rust implementation
\href{https://github.com/ammkrn/nanoda_lib}{Nanoda}.
The combined statement uses only \lean{propext},
\lean{Classical.choice} and \lean{Quot.sound} as axioms.
These checks ran on the same computer.

The mathematical interpretation of
the formal statement, the correspondence of this exposition to the
code, and the relation to earlier work call for separate review.
In particular, the earlier-band estimates in
Section~\ref{sec:central} suppress finite constants recorded in the
source. A reader checking the proof should examine the averaging
before marker conditioning, the construction of one law for all
tiles in a partition, and the order of parameter choices.

\subsection{Research process and use of AI}
The author's research on representing patterns of action led to a
question about choosing a ranking before learning which options are
feasible. OpenAI Codex formulated this special case. Grouping options
by score and taking cumulative unions from highest to lowest led
to the chain-cover problem of Nagy and Patkós. The author directed
the study of Question~4.1 and requested a machine-checkable proof.

OpenAI Codex played a substantial role in devising the construction,
developing the estimates and proofs in Sections~2--5, writing the
Lean formalization and verification scripts, searching the literature,
preparing references, and drafting and revising the manuscript.
Anthropic Claude reviewed the statement and parts of an earlier
argument. That review did not independently reproduce the Lean build
or verify the central likelihood estimates.

Finite computations helped identify obstacles. For instance, a
product of chain pieces can miss the lowest ranks of a cell.
The proof uses no numerical extrapolation. Independent human review
remains pending.


\begin{thebibliography}{9}
\bibitem{graded}
N. Beauchamp,
\href{https://github.com/OneMoreCupOfCoffee/graded-chain-covers/releases/tag/v1}{\emph{Chain covers in powers of finite graded posets}},
companion preprint (2026).

\bibitem{btk}
N.~G. de Bruijn, C. van Ebbenhorst Tengbergen and D. Kruyswijk,
\href{https://pure.tue.nl/ws/files/4373475/597494.pdf}{On the set of divisors of a number},
\emph{Nieuw Arch. Wiskunde} (2) \textbf{23} (1951), 191--193.

\bibitem{kk}
J. Kahn and P.~M. Kayll,
\href{https://doi.org/10.1006/jcta.1997.2761}{Fractional v. integral covers in hypergraphs of bounded edge size},
\emph{J. Combin. Theory Ser. A} \textbf{78} (1997), 199--235.

\bibitem{lovasz}
L. Lovász,
\href{https://doi.org/10.1016/0012-365X(75)90058-8}{On the ratio of optimal integral and fractional covers},
\emph{Discrete Math.} \textbf{13} (1975), 383--390.

\bibitem{np}
Z.~L. Nagy and B. Patkós, \emph{Chain Covers in the Boolean Lattice},
\href{https://arxiv.org/abs/2606.29385v2}{arXiv:2606.29385v2} (2026),
Conjecture 1.3, Theorem 1.4 and Question 4.1.
\end{thebibliography}
\end{document}